\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,graphicx,microtype}
\usepackage[letterpaper,hmargin=1.13in,vmargin=1.06in,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{135C65}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={A lower bound of 0.4528 for Bloch's constant by adaptive recentering}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathbb C}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\dotp}[2]{\langle #1,#2\rangle}

\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\Rstar}{R_*}
\newcommand{\mc}{\mathcal M}
\newcommand{\BB}{\mathcal B}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Adaptive recentering for Bloch's constant]{A lower bound of 0.4528 for Bloch's constant\\ by adaptive recentering}
\newcommand{\PaperAuthor}{PeiFeng Zeng}
\author{\PaperAuthor}
\hypersetup{pdfauthor={\PaperAuthor}}
\address{Hunan University of Technology, Zhuzhou, Hunan, China}
\email{\href{mailto:2056376516@qq.com}{2056376516@qq.com}}
\date{December 21, 2026. Preprint. Not peer reviewed.}
\begin{document}
\begin{abstract}
We prove that every holomorphic function $f$ on the unit disk with
$|f'(0)|=1$ maps an open subset bijectively onto an open disk of radius
$283/625=0.4528$. In particular, the classical Bloch constant satisfies
$B\ge 0.4528$, improving G.~Du's lower bound of $0.452015$. We retain
Du's 223 affine minorants and their dual witnesses. By subdividing 32 of
the 137 original coefficient boxes, we obtain 260 boxes on which we choose
disk centers and projections for 65,340 arcs. A five-strip argument shows
that on one original box, no single admissible center can certify even
$0.4525$ with the same minorants. The lower bound and the exact open-disk
statement are proved in Lean~4. A separate rational computation checks
the finite inequalities.
\end{abstract}
\maketitle

\section{The result and its scope}

Write $\D=\{z\in\C:|z|<1\}$ and let $D(c,r)$ denote an open Euclidean disk.
For $f$ holomorphic on $\D$, let $\beta(f)$ be the supremum of radii $r$ for
which there is an open set $U\subset\D$ such that $f|_U$ is injective and
$D(c,r)\subset f(U)$ for some $c$. Restricting $U$ to the inverse image
of this disk gives a biholomorphic map onto the disk. The classical Bloch
constant is $B=\inf_{f'(0)=1}\beta(f)$. Bloch's theorem
\cite{Bloch} gives $B>0$. The injectivity condition distinguishes
this problem from the corresponding covering problem for Landau's constant.

\begin{theorem}\label{thm:main}
Let $f$ be holomorphic on $\D$ with $|f'(0)|=1$. There exist $c\in\C$ and
an open set $U\subseteq\D$ such that
\[
 f|_U\text{ is injective},\qquad f(U)=D(c,\Rstar),\qquad
 \Rstar=\frac{283}{625}=0.4528.
\]
In particular, $B\ge\Rstar$.
\end{theorem}

The radius in the theorem is attained as an open disk. This assertion
does not follow just by taking a supremum of admissible radii; nor does
it assert attainment of the unknown optimal constant $B$.

We use Landau's reduction \cite{Landau} and Bonk's distortion estimate
\cite{Bonk}. Wikstr\"om \cite{Wik} obtained $B\ge\sqrt3/4+0.0153$ using
linear programming and affine lower bounds depending on the first few
free coefficients of the derivative. Tanaka's multi-radius certificate
\cite{Tanaka} gives $0.44841271$. Du \cite{Du} certified $0.452015$ using
inclined projections, coefficient constraints and nonzero disk centers.
Our gain over this last bound is $157/200000=0.000785$. We use Du's ten coefficient
constraints and 223 affine minorants, including their original numerical
witnesses. We do not optimize any of these dual witnesses.

The change is in the order of the geometric choices. We allow more centers
by refining selected coefficient boxes and optimize the angular assignments
jointly with those centers. The obstruction in Section~\ref{sec:barrier}
shows that changing only the centers and angular assignments on the old
boxes cannot produce Theorem~\ref{thm:main} by this particular test.
All indices of boxes, arcs, and minorants below start at zero.

\section{Reduction to one circle}\label{sec:analysis}

Put $r_0=1/\sqrt3$. Let $\BB$ consist of holomorphic functions $F$ on $\D$
satisfying
\begin{equation}\label{eq:class}
 F(0)=0,\qquad F'(0)=1,\qquad (1-|z|^2)|F'(z)|\le 1\quad(z\in\D).
\end{equation}
\begin{lemma}[Transfer at a prescribed radius]\label{lem:transfer}
Let $R>0$. If every $F\in\BB$ has a schlicht disk of radius $R$, then
every holomorphic $f$ on $\D$ with $|f'(0)|=1$ maps an open subset
of $\D$ injectively onto a disk of radius $R$.
\end{lemma}
\begin{proof}
Write $m_g(z)=(1-|z|^2)|g'(z)|$ and $\phi_p(z)=(z+p)/(1+\bar pz)$.
The identity $(1-|z|^2)|\phi_p'(z)|=1-|\phi_p(z)|^2$ gives
$m_{g\circ\phi_p}=m_g\circ\phi_p$.

First let $g'(0)=1$ and $0<s<R$. Choose $s/R<\rho<1$ and put
$g_\rho(z)=g(\rho z)/\rho$. The continuous function $m_{g_\rho}$
on $\overline\D$ vanishes on the boundary and takes the value $1$ at
zero. Its maximum $M\ge1$ is attained at some $p\in\D$. Thus
\[
 \frac{g_\rho\circ\phi_p-g_\rho(p)}{(g_\rho\circ\phi_p)'(0)}\in\BB,
 \qquad |(g_\rho\circ\phi_p)'(0)|=M.
\]
Undoing these maps gives a schlicht disk of radius $\rho M R>s$ for
$g$, hence also one of radius $s$.

Now consider $f$ as in the lemma. If $m_f\le1$ everywhere, then
$(f-f(0))/f'(0)\in\BB$, and returning to $f$ preserves radii.
Otherwise choose $a\in\D$ with $m_f(a)>1$. Set
\[
 b=(1-|a|^2)f'(a),\qquad g=(f\circ\phi_a-f(a))/b.
\]
Then $g'(0)=1$ and $|b|=m_f(a)>1$. Apply the first step at
$s=R/|b|<R$. The automorphism $\phi_a$ carries the open set of
injectivity for $g$ to one for $f$, and the affine map $w\mapsto bw+f(a)$
restores radius $R$. In either case, if $D(c,R)\subseteq f(V)$ on the
resulting open set of injectivity, $U=V\cap f^{-1}(D(c,R))$ is open
and $f(U)=D(c,R)$.
\end{proof}

Write $F'(z)=1+\sum_{k\ge1}c_kz^k$. Comparing the terms of order one
and two in \eqref{eq:class}, along directions that make the first nonzero
term real and positive, gives $c_1=0$ and $|c_2|\le1$. Rotation
$F(z)\mapsto e^{-i\theta}F(e^{i\theta}z)$ multiplies $c_k$ by $e^{ik\theta}$.
Make $c_2$ real and nonpositive. The remaining rotation through $\pi$ and
conjugation $F(z)\mapsto\overline{F(\bar z)}$ allow us to assume
\begin{equation}\label{eq:params}
 c_2=a\in[-1,0],\qquad c_3=u+iv,\qquad u,v\ge0.
\end{equation}
These symmetries preserve schlicht radii.

\begin{lemma}[Bonk's circle and the disk test]\label{lem:disk}
Every $F\in\BB$ is injective on $D(0,r_0)$. Suppose that for every $|z|=r_0$
one has $|F(z)|\ge\rho_0$ and $|F(z)-c|\ge R$, where $|c|<\rho_0$ and $R>0$.
Then $D(c,R)\subset F(D(0,r_0))$.
\end{lemma}
\begin{proof}
Here is the part of Bonk's argument that we need. For $|\eta|=1$ put
\[
 g(w)=\left(\frac{3+w}{4}\right)^2
 F'\!\left(\eta\frac{\sqrt3}{4}(1-w)\right).
\]
On $|w|=1$ we have $|(3+w)/4|^2=1-3|1-w|^2/16$, so $|g|\le1$.
Also $g(1)=1$ and $g'(1)=1/2$, since $c_1=0$. By the maximum principle
$g$ maps $\D$ into $\D$. Letting a real argument tend to $1$ in the
Schwarz--Pick inequality gives, for $-1<w<1$,
\[
 \frac{|1-g(w)|^2}{1-|g(w)|^2}\le\frac{1-w}{2(1+w)},\qquad
 \re g(w)\ge\frac{1+3w}{3+w}.
\]
Set $w=1-4t/\sqrt3$. It follows that
\[
 \re F'(t\eta)\ge\frac{1-\sqrt3\,t}{(1-t/\sqrt3)^3}>0
 \qquad(0<t<r_0).
\]
Integration on a line segment shows that every divided difference on
$D(0,r_0)$ has positive real part. Thus $F$ is injective there.
The boundary of its image lies in $F(\{|z|=r_0\})$ by compactness and
openness. The segment from zero to $c$ therefore stays inside the image,
as does every segment from $c$ to a point of $D(c,R)$.
\end{proof}

\section{From derivative samples to supporting inequalities}\label{sec:dual}

We describe the derivation to specify exactly what the numerical data must
prove. Identify a complex number with its real coordinate pair and write
$\dotp{z}{w}=\re(\bar z w)$. For $k\ge 2$, Cauchy's estimate on the circle
of radius $\sqrt{k/(k+2)}$ gives
\begin{equation}\label{eq:cauchy}
 |c_k|\le b_k:=\sqrt{\frac{(k+2)^{k+2}}{4k^k}}
 \le\frac e2(k+2)<\frac32(k+2).
\end{equation}
Take finitely many triples $(\lambda_j,z_j,\xi_j)$ with $\lambda_j\ge0$,
$|z_j|<1$, $|\xi_j|\le1$. Define
\[
 L=\sum_j\lambda_j,\qquad
 D_k=\overline{\sum_j\lambda_j(1-|z_j|^2)\xi_j z_j^k}.
\]
The choice of conjugation matters. Applying \eqref{eq:class} to each
$\re(\xi_j F'(z_j))$ yields
\begin{equation}\label{eq:dual}
   \sum_{k\ge0}\dotp{D_k}{c_k}\le L,\qquad c_0=1.
\end{equation}
The series converges absolutely by \eqref{eq:cauchy}. For a direction
$d\in\C$ with $|d|\le1$, set $W_k=d r_0^{k+1}/(k+1)$ and $H_k=D_k+W_k$.
Adding the nonpositive quantity $\sum_{k\ge0}\dotp{D_k}{c_k}-L$ to
the projection $\dotp{d}{F(r_0)}$ gives
\begin{equation}\label{eq:minor}
 \dotp{d}{F(r_0)}\ge
 \re H_0-L-\sum_{k\ge4} b_k|H_k|
       +\dotp{H_2}{c_2}+\dotp{H_3}{c_3}.
\end{equation}
For a feasible lower estimate one may replace $H_2,H_3$ by rational pairs
$P_2,P_3$, subtracting $|H_2-P_2|+3.31|H_3-P_3|$ from the constant once
$|c_3|\le3.31$ has been established. No claim of strong duality is needed.

\subsection{Coefficient constraints}
First use \eqref{eq:dual} alone. Write
$C=L-\re D_0+\sum_{k\ge4}b_k|D_k|$. Rotating the function so that its
third coefficient is real and nonnegative shows that
$(\re D_3)|c_3|\le C+|D_2|$. The first set of cap samples in \cite{Du}
gives, at scale $Q=2^{36}$,
\[
 Q\re D_3\ge 2532498249,\qquad Q(C+|D_2|)\le8344300950.
\]
Their ratio gives $|c_3|\le8344300950/2532498249<3.31$. This step does not
assume a sector condition on $c_2$ or $c_3$. In the coordinates of
\eqref{eq:params}, the ten sets of cap samples give ten inequalities
$A a+Uu+Vv\le b$, obtained by rounding the coefficients of
$(\re D_2)a+(\re D_3)u+(\im D_3)v\le C$ and adding the rounding losses to
the right side. They rule out fourteen boxes by taking the minimum on each
box. All other boxes lie in
\[
                \mathcal P=[-1,0]\times[0,331/100]^2.
\]

\subsection{The dictionary}
Let $\mc$ consist of Du's 223 records $(d,e_0,P_2,P_3)$ and their complex
conjugates, with the real scalar $e_0$ unchanged. The entries have
denominator $Q$. Every record certifies
\begin{equation}\label{eq:dictionary}
 \dotp{d}{F(r_0)}\ge e_0+\dotp{P_2}{c_2}+\dotp{P_3}{c_3}.
\end{equation}
Here $c_2,c_3$ need not be in the chosen sectors: only the two norm bounds
are used in \eqref{eq:minor}. Conjugate records follow by conjugating $F$.
The record with index 187 has $d=1$ and satisfies
\[
 e_0-|P_2|-3.31|P_3|\ge
 \frac{32623580112-2517189545-3.31\cdot232256785}{Q}>0.4268.
\]
Applying this record after rotation proves the origin estimate in
Lemma~\ref{lem:disk} with $\rho_0=0.4268$.

\subsection{A separate rational check of the dictionary}\label{sec:tails}
For clarity, we give a second way to check the finite data that does not use
the fixed-point power recursion of the formal proof. The separate
\code{verify.py} uses $K=144$ and $P=2^{144}$. Define
\[
 T_K(t)=\frac{3t^{K+1}}2\frac{K+3-(K+2)t}{(1-t)^2}.
\]
By \eqref{eq:cauchy}, an upper bound for the omitted sum in
\eqref{eq:minor} is
\[
 T_K\!\left(\frac{\lceil0.58Q\rceil}{Q}\right)
   +\sum_j\lambda_j T_K\!\left(\frac{\lceil Q|z_j|\rceil}{Q}\right).
\]
Indeed $r_0<0.58$, and we have dropped factors of modulus at most one.
The first term is omitted for the caps. All arguments are checked to be
less than one. The checker sums the Gaussian-integer numerators of $D_k$
over the common denominator $Q^{k+4}$ before rounding. For $W_k$ it uses
$\lfloor P/\sqrt3\rfloor=\lfloor\sqrt{\lfloor P^2/3\rfloor}\rfloor$
and $r_0^2=1/3$. After scaling by $P$, flooring the component of $D_k$,
the amplitude of $W_k$, and the product with a component of $d$ costs less
than three units per component. Six units therefore suffice in Euclidean
norm. Norms, Cauchy bounds, and tail costs are rounded outward using integer
square roots and ceiling division. These checks apply to all 11,140 samples;
they are independent of the optimization tolerances.

\section{Adaptive recentering and the proof of the bound}\label{sec:cover}

For a box $E\subset\mathcal P$, an angle $\theta$, a record $m\in\mc$, and
a candidate center $c$, let $w=e^{i\theta}$ and define
\begin{align}
 h_m(\theta;a,u,v,c)
 &=e_0+\dotp{P_2}{aw^2}+\dotp{P_3}{(u+iv)w^3}-\dotp{wd}{c},\label{eq:h}\\
 H_{E,m}(\theta,c)&=\min_{(a,u,v)\in E}h_m(\theta;a,u,v,c).\notag
\end{align}
The minimum requires just three choices of interval endpoints. By applying
\eqref{eq:dictionary} to $\bar w F(wz)$, for the actual coefficients in $E$ we have
\begin{equation}\label{eq:proj}
 H_{E,m}(\theta,c)\le h_m(\theta;a,u,v,c)
 \le\dotp{wd}{F(r_0w)-c}\le |F(r_0w)-c|.
\end{equation}
In particular the record may depend on the angle, but the center must work
for the entire circle.

\begin{lemma}[Whole-arc test]\label{lem:arc}
Let $A_E=\max_E|a|$, $U_E=\max_E|u+iv|$, and put
$M=|c|+4A_E|P_2|+9U_E|P_3|$. For an arc $[\alpha,\beta]$ of length
$0<\Delta=\beta-\alpha<\pi/2$, a lower bound on $|F(r_0w)-c|$ throughout
the arc is
\begin{equation}\label{eq:arc}
 \min_{\theta\in\{\alpha,\beta\}}H_{E,m}(\theta,c)
       -\frac{M}{2}\frac{1-\cos\Delta}{1+\cos\Delta}.
\end{equation}
\end{lemma}
\begin{proof}
Fix the coefficients first. The trigonometric polynomial $h_m$ has second
derivative of absolute value at most $M$. Subtracting $M\theta^2/2$ gives a
concave function. The loss below the chord of $h_m$ is therefore at most
$M(\theta-\alpha)(\beta-\theta)/2\le M\Delta^2/8$. Use
$\Delta/2\le\tan(\Delta/2)$ and \eqref{eq:proj}. This argument never
differentiates the pointwise minimum over the box.
\end{proof}

\subsection{Grid and search}
The tabulated integers $0=t_0<t_1<\cdots<t_{90}=10000$ give the nodes
\begin{equation}\label{eq:grid}
 w_{90q+j}=i^q\frac{10^8-t_j^2+20000i t_j}{10^8+t_j^2},
 \qquad 0\le j<90,\quad 0\le q<4,\quad w_{360}=w_0.
\end{equation}
These are rational points of the circle, not assumed to be equally spaced.
For nodes $w_j,w_{j+s}$ the cosine in \eqref{eq:arc} is their real inner
product. The new certificate uses $s=1$ or $2$ and a center
$c=(X+iY)/10000$ with integer coordinates for each box.

For reproducibility, the search alternates between two finite problems.
At a center $c_0$, choose for each arc $I$ a record $m_I$ maximizing
\eqref{eq:arc}. Freeze the curvature penalties $p_I$ at $c_0$. Since
$H_{E,m}(\theta,c)=H_{E,m}(\theta,0)-\dotp{wd}{c}$, the next center is
obtained from a linear program in three real unknowns $\re c,\im c,t$:
\begin{equation}\label{eq:lp}
 \max t,\qquad t+\dotp{w d_{m_I}}{c}
   \le H_{E,m_I}(\theta,0)-p_I
   \quad (I\text{ an arc},\ w=e^{i\theta}\text{ an endpoint of }I).
\end{equation}
We constrain each coordinate to $[-1/4,1/4]$. The next assignment recomputes
the penalties; the frozen ones are never used as proof. After rounding the
center, we test nearby lattice points and reassign all records. An unsuccessful
box is bisected along a coordinate maximizing
$2.8\,\mathrm{width}(a)$, $\mathrm{width}(u)$, or $0.83\,\mathrm{width}(v)$.
The weights and starting centers are heuristics. The proof uses neither
convergence nor optimality of \eqref{eq:lp}.

\begin{table}[ht]
\centering
\caption{Geometric certificates with the same dual data. The final column is the minimum after outward rounding, before division by $2^{36}$.}
\label{tab:counts}
\begin{tabular}{@{}lrrr@{}}
\toprule
Certificate & Covered boxes & Arcs & Minimum integer \\
\midrule
Du \cite{Du}, recomputed &137&25,740&31,066,432,716\\
Intermediate search, target $0.45265$ &160&34,380&31,105,872,374\\
Final search, target $0.4528$ &260&65,340&31,116,192,297\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The finite certificate}\label{sec:certificate}
Of the original 137 covered boxes, 33 already pass the new threshold with
their old witnesses. Another 72 pass after changing the witnesses without
subdivision. The remaining 32 yield 155 boxes after 123 bisections: 57 in
$a$, 41 in $u$, and 25 in $v$. Of the final boxes, 103 use 360 arcs each and
157 use 180. The largest $X^2+Y^2$ is $1{,}284{,}130<4268^2$. Table~\ref{tab:counts}
reports the minima for the fixed-point test of \cite{Du}. The intermediate
run is included for comparison; only the final cover is used in the theorem.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:transfer} it suffices to work in $\BB$. After the
symmetries in \eqref{eq:params}, the ten verified constraints
exclude the 14 pruned boxes. The remaining 260 boxes, together with those
14, cover $\mathcal P$: this is checked recursively in the formal proof.
Alternatively, the boxes are closed, contained in $\mathcal P$, and have
pairwise disjoint interiors and total volume $109561/10000=\mathrm{vol}(\mathcal P)$.
A nonempty relatively open complement would have positive volume.

Choose a covered box containing the coefficients. On each of its arcs the
fixed-point lower estimate for \eqref{eq:arc}, scaled by $Q$, is at least
\[
 31{,}116{,}192{,}297>31{,}116{,}179{,}067=\lceil Q\Rstar\rceil.
\]
The finite checks are specified in Sections~\ref{sec:tails} and
\ref{sec:audit}. Thus $|F(z)-c|\ge\Rstar$ for the entire circle with the
same $|c|<0.4268$. The origin estimate and Lemma~\ref{lem:disk} give the
required disk for the normalized function. The symmetries preserve its
radius, so Lemma~\ref{lem:transfer} gives the asserted image equality.
\end{proof}

\subsection{A worked arc}
The minimum occurs on leaf 157, arc 88, with
\[
 E=[-1,-3/4]\times[0,331/800]\times[662/800,993/800],
 \qquad c=(29-728i)/10000.
\]
The nodes are $w_{176}$ and $w_{178}$, with $t_{86}=9325$ and $t_{88}=9657$.
Code $371=2\cdot185+1$ denotes the conjugate of record 185. The actual
inputs to \eqref{eq:h} are
\begin{align*}
 Qd&=67320701520-13794550722i, & Qe_0&=33407872483,\\
 QP_2&=3453412131-1171951701i, & QP_3&=705831656-285414223i.
\end{align*}
The function \code{evalMinorantOnBox} gives endpoint values $31{,}159{,}995{,}087$ and
$31{,}120{,}550{,}407$. Subtracting the curvature charge $4{,}358{,}110$
from the smaller value leaves the final minimum, or 13,230 integer units
above the required ceiling.

\section{An obstruction on the original partition}\label{sec:barrier}

The box giving the minimum in the original certificate is
\begin{equation}\label{eq:oldbox}
 E_{32}=[-1,-31/32]\times[1986/3200,2317/3200]\times[0,331/3200].
\end{equation}
The following obstruction allows a continuum of centers, no curvature
penalty, and a separate record at every node. It is thus a test of the
partition and dictionary, not of the particular search algorithm.

\begin{proposition}\label{prop:barrier}
For every $c=x+iy$ with $|y|\le1/2$, there is a node $w_j$ of
\eqref{eq:grid} with $4\mid j$, $0\le j<360$, such that
\[
    \max_{m\in\mc} H_{E_{32},m}(\arg w_j,c)<181/400=0.4525.
\]
\end{proposition}

\begin{proof}
For fixed $j,m$ write $H_{E_{32},m}=b_{jm}-A_{jm}x-B_{jm}y$, where
$A_{jm}+iB_{jm}=w_jd$. In each row of Table~\ref{tab:barrier} join
$(x_l,y_l)$ and $(x_r,y_r)$ by the line $x=s(y)$, dividing the tabulated
coordinates by $10^6$. The following checks are made for all 446 codes:
\begin{enumerate}
\item $A_{j_+,m}>0$ and $A_{j_-,m}<0$;
\item for both indices $j_+,j_-$ and both endpoints of the line segment,
      $b_{jm}-A_{jm}x-B_{jm}y<181/400$.
\end{enumerate}
These are rational tests. In detail, write $w_j=X+iY$,
$w_j^2=L+iN$, $w_j^3=S+iT$, $P_2=p+iq$, $P_3=r+is$. For
$a'=pL+qN$, $u'=rS+sT$, $v'=sS-rT$, the formula used is
\[
 b_{jm}=e_0+\frac{\min(-3200a',-3100a')+\min(1986u',2317u')+
                  \min(0,331v')}{3200}.
\]
The final column of the table rounds down the least difference from the
threshold over both endpoints, both nodes, and all codes. By affinity,
both indices fail along the segment. If $x\ge s(y)$, all records still
fail at $j_+$; if $x\le s(y)$, they all fail at $j_-$. The five closed
$y$-intervals exhaust $[-1/2,1/2]$.
\end{proof}

\begin{table}[ht]
\centering
\caption{Five separating segments for $E_{32}$. Coordinate entries are in
millionths; the slack column is in billionths.}
\label{tab:barrier}
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$10^6y_l$&$10^6y_r$&$j_+$&$j_-$&$10^6x_l$&$10^6x_r$&Slack\\
\midrule
$-500000$&$-109000$&328&184&$-90491$&3910&51,617\\
$-109000$&$-85000$&336&184&3950&7942&12,938\\
$-85000$&15000&352&184&7836&12487&120,661\\
15000&120000&16&176&12765&2662&380,233\\
120000&500000&32&176&445&$-90240$&2,478,488\\
\bottomrule
\end{tabular}
\end{table}

Every stride allowed by the original checker ($1,2,4$) contains these
nodes. Moreover, its permitted centers satisfy $|c|<0.4268$. Hence no
single such center on $E_{32}$ can establish the new target by the same
boxwise affine test. This does not exclude a better dictionary, further
constraints on feasible coefficients, or a center depending on those
coefficients. In particular the proposition is not an upper bound on $B$.

\begin{figure}[ht]
\centering
\includegraphics[width=.94\linewidth]{slices.pdf}
\caption{The 19 descendants of $E_{32}$ in the new proof. Each panel fixes
$v=\im c_3$ and plots $u=\re c_3$ against $a=c_2$. The labels are new leaf
indices; color records the imaginary part of the selected disk center.
The two internal slice boundaries in $v$ are $331/12800$ and $331/6400$.}
\label{fig:slices}
\end{figure}

\section{Verification and provenance}\label{sec:audit}

\paragraph{Formal statements.}
The separate Lean project uses Lean 4.36.0 and Mathlib v4.36.0.
Importing \code{Solution} exposes both formulations of the result.
The declaration \code{C57a.bloch\_endpoint} in \code{Bloch/Endpoint.lean}
gives the open set, injectivity and image equality of Theorem~\ref{thm:main}
under $|f'(0)|=1$. The transfer in Lemma~\ref{lem:transfer} uses
\code{C57a.endpoint\_of\_blochClass} followed by the restriction
\code{HasSchlichtDisk.exact\_image}.

The declaration \code{C57a.c57a\_bloch\_lower\_bound} retains the form of
Du's statement: it asserts the bound $452800/1000000$,
the weaker comparison with $\sqrt3/4+0.019$, and image containment for
each smaller radius when $f'(0)=1$.

The separate declaration \code{C57a.Barrier.no\_uniform\_centre} is the real-variable obstruction
for the explicit integer planes in \code{BarrierData.lean}. Those planes
encode the preceding formula for $b_{jm}$ after clearing denominators,
with center coordinates in millionths. The identification of this finite
test with the notation of Proposition~\ref{prop:barrier} is given above;
the main bound does not rely on the obstruction.

\paragraph{Reproducibility.}
The formalization and numerical witnesses are separate from the TeX source.
In the Lean project root, with the pinned dependencies, run
\begin{verbatim}
lake exe cache get
lake build AxiomAudit
lake env lean AxiomAudit.lean
python -B verify.py
python -B negative_tests.py
python -B diagnostics.py
\end{verbatim}
The local build passed the kernel checks and all three axiom guards:
\code{propext}, \code{Classical.choice}, and \code{Quot.sound} only.
Lean checks the threshold inequalities. The minima in Table~\ref{tab:counts}
are separate fixed-point statistics from \code{diagnostics.py}.
With assertions enabled, \code{verify.py} reads the numerical witnesses,
recomputes the moments as in Section~\ref{sec:tails}, checks exact volumes,
and evaluates the endpoint harmonics rationally. It gives $31{,}116{,}192{,}755$
on the same limiting arc. Delayed endpoint rounding and a tighter norm bound
for the curvature charge account for the 458-unit difference. Neither check
trusts a floating-point solver. The negative tests require rejection of
both an increased target and a corrupted minorant; they are not upper bounds.

\paragraph{Attribution.}
The analytic formalization, fixed-point arithmetic and soundness proofs,
sample lists, and lookup tables are due to G.~Du \cite{Du}. This adaptation
changes the threshold, partition, centers, arc assignments, and associated
proof data. It adds the endpoint transfer, the five-strip certificate and
the separate arithmetic replay. The separately distributed code and data retain Du's
\href{https://creativecommons.org/licenses/by-nc-sa/4.0/}{CC BY-NC-SA 4.0}
license. No endorsement by the cited authors is implied.

\paragraph{AI assistance and limitations.}
OpenAI's Codex assisted with mathematical arguments, witness search,
Lean and Python code, literature checks, and drafting and revising the text.
The project initiator reported a separate Lean check of the endpoint
statement, which was incorporated into the proof. Formal verification does not
establish bibliographic priority, peer review, or optimality.

\end{document}